\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp spatial covariance of long parking times on the line},
            pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Cat}{\mathrm{Cat}}
\DeclareMathOperator{\Cov}{Cov}
\title{Sharp spatial covariance of long parking times on the line}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In synchronous parking on the integer line, each site initially holds a
car with probability \(p\) and a parking spot otherwise, independently
across sites. Cars perform simple symmetric random walks until they park.
For \(0<p<1/2\), we study the indicators that cars from two prescribed
sites remain active at time \(t\). At separation \(\lfloor at^{1/3}\rfloor\)
with fixed \(a>0\), their covariance is eventually positive. Its negative
logarithm divided by \(t^{1/3}\) converges to
\(\inf_{\ell\ge a}\{I_p\ell+\pi^2/\ell^2\}\), where
\(I_p=-\log(2\sqrt{p(1-p)})\). The rate is constant up to
\((2\pi^2/I_p)^{1/3}\) and strictly increasing thereafter.
We retain the histories of individual cars in a renewal decomposition
at permanently vacant spots. After centering, the contribution from
distinct gaps is exponentially smaller than the probability of joint
survival in one gap, even when the product of the marginals exceeds
that probability. We also obtain the exact marginal rate
\(\frac32(\pi I_p)^{2/3}\). Conditional on survival of the car from
the origin, the length of its gap divided by \(t^{1/3}\) concentrates
exponentially around \((\pi^2/I_p)^{1/3}\).
\end{abstract}

\noindent\textbf{Keywords}\quad Parking process, interacting random walks,
renewal theory, spatial covariance, confinement

\smallskip
\noindent\textbf{Mathematics Subject Classification (2020)}\quad
60K35, 60G50, 60K05

\section*{Acknowledgments}

\newpage
\section{Introduction}

A car that remains active for a long time needs room to move. Two cars
can use the same interval, provided it spans their starting sites.
This constraint produces a transition in the decay rate of their
covariance. At large separations almost all surviving pairs occupy
separate intervals, yet pairs in a common interval still determine the
covariance.

Independently at each site of \(\Z\), place a car with probability
\(p\in(0,1/2)\) and a single parking spot with probability \(q=1-p\).
A car site has no spot. At each integer step all active cars make
independent simple symmetric nearest-neighbor jumps simultaneously.
At each vacant spot receiving arrivals, one arrival chosen uniformly
parks forever. Choices are independent across spots and steps.
All remaining cars continue walking.

Let \(A_t(x)\) indicate that a car started at \(x\) and is still active
after the parking decisions of step \(t\). For \(a>0\) set
\[
 h=t^{1/3},\quad d=\lfloor ah\rfloor,\quad
 \mu_t=\Prob(A_t(0)=1),\quad C_t(a)=\Cov(A_t(0),A_t(d)).
\]
We take integer \(t\to\infty\) with \(p\) fixed. Write
\(v=q-p\), \(r=2\sqrt{pq}\) and \(I=I_p=-\log r>0\). For \(b>0\)
define
\[
 F_b(\ell)=I\ell+\frac{b\pi^2}{\ell^2}\quad(\ell>0),\qquad
 R_b(a)=\inf_{\ell>0,\,\ell\ge a}F_b(\ell)\quad(a\ge0).
\]

\begin{theorem}[Spatial covariance]\label{thm:cov}
For every fixed \(a>0\), \(C_t(a)>0\) for all sufficiently large \(t\).
With \(\ell_1=(2\pi^2/I)^{1/3}\),
\[
 \lim_{t\to\infty}-t^{-1/3}\log C_t(a)=R_1(a)=
 \begin{cases}
  \frac32 I\ell_1,&0<a\le\ell_1,\\
  Ia+\pi^2/a^2,&a>\ell_1.
 \end{cases}
\]
The second branch is strictly increasing.
\end{theorem}

A \emph{permanent vacancy} is a spot that never fills. Consecutive
permanent vacancies \(x<y\) determine a \emph{gap} of length \(y-x\)
and interior \((x,y)\cap\Z\). By Lemma~\ref{lem:density} such vacancies
occur arbitrarily far in both directions. On \(A_t(0)=1\) let \(N\)
be the length of the gap whose interior contains \(0\).

\begin{theorem}[One-car survival]\label{thm:one}
We have
\[
 \lim_{t\to\infty}-t^{-1/3}\log\mu_t
 =R_{1/2}(0)=\tfrac32(\pi I)^{2/3}.
\]
For \(\ell_*=(\pi^2/I)^{1/3}\) and every \(\epsilon>0\) there is
\(c_\epsilon>0\) such that for all large \(t\),
\[
 \Prob\left(\left|N/h-\ell_*\right|\ge\epsilon
       \,\middle|\,A_t(0)=1\right)\le e^{-c_\epsilon h}.
\]
\end{theorem}

\subsection{Earlier work and proof strategy}

Damron, Lyu and Sivakoff \cite[Theorem~1.1]{DLS} proved
\(e^{-C(p)h}\le\mu_t\le p\,e^{-c(p)h}\) for positive constants
\(c(p),C(p)\) throughout \(0<p<1/2\). Their parking time is zero
in the absence of an initial car. Theorem~\ref{thm:one} identifies
the rate and the typical gap length under survival.
Bou-Rabee and Panagiotis \cite[Theorem~1.1]{BP} give settling-time
bounds for more general initial laws and dimensions. Their correlation
bound \cite[Remark~9.5]{BP} concerns local functions of the terminal
odometer and vacancies. Here the observables depend on the identities
of the cars active at a specified time.

Varin \cite[Theorems~1.8 and~3.13]{Varin} obtained the Catalan spacing
law for the final holes in the golf model and identified the terminal
vacancy law for synchronous parking. We derive the spacing law directly
in the synchronous model, retaining the histories inside each gap.
All result numbers in citations refer to the arXiv versions listed below.

For integer \(d\ge1\) write \(S_t(d)\) and \(D_t(d)\) for the joint
survival probabilities from \(0,d\) with the starts in the same gap
and in distinct gaps, respectively. At \(d=\lfloor ah\rfloor\ge1\),
\begin{equation}\label{split}
 C_t(a)=S_t(d)+E_t(d),\qquad E_t(d)=D_t(d)-\mu_t^2.
\end{equation}
For a common gap of length about \(\ell h\), the logarithmic costs
are \(I\ell h\) for the gap and \(\pi^2h/(2\ell^2)\) for each walk.
To realize both costs together we protect the two cars while the
remaining spots fill. This gives rate \(R_1(a)\) for \(S_t(d)\).
For large \(a\) this exceeds \(2R_{1/2}(0)\), so \(\mu_t^2\) is
exponentially larger than \(S_t(d)\). Centering inside the renewal
sum yields a bound on \(|E_t(d)|\) with rate \(R_4(a)>R_1(a)\).

\section{Renewal at permanent vacancies}

Give each site, independently of its type, a sequence of fair signs
and a sequence of uniform priorities on \([0,1]\), all variables
independent. The signs specify an \emph{assigned walk} starting there.
A car follows this walk while active, using its starting site's
\(s\)-th priority at step \(s\). The smallest priority wins, with ties
of priorities almost surely absent. The process is translation
equivariant and measurable since each local observation through a fixed
time depends on finitely many sites. In the \emph{isolated process}
on an interval or half-line, use only its own inputs and remove cars
upon exit, recording every exit.

\begin{lemma}\label{lem:density}
For the event \(V_x\) of a permanent vacancy at \(x\), \(\Prob(V_x)=v\).
Almost surely the permanent vacancies are unbounded in both directions
and every car parks in finite time.
\end{lemma}

\begin{proof}
We recall the argument on the line for the parking law of Damron,
Gravner, Junge, Lyu and Sivakoff \cite[Theorem~2.2 and Lemma~4.9]{DGLJS}.
Let \(M(x,y)\) indicate that a car from \(x\) parks at \(y\).
By stationarity and nonnegativity,
\[
 q-\Prob(V_0)=\sum_{x\in\Z}\E M(x,0)=\sum_{y\in\Z}\E M(0,y)\le p.
\]
Thus \(\Prob(V_0)\ge v>0\). By ergodicity of the independent site
inputs the vacancies have density \(\Prob(V_0)\) on both half-lines.
Recurrence and a countable intersection ensure that almost surely
every assigned walk visits every integer.
A car active forever would therefore reach a permanent vacancy, whereas
any arrival there would fill it. Hence the last sum equals \(p\).
\end{proof}

For \(n\ge1\) let \(B_n\) be the event that the isolated process on
\(J_n=\{1,\ldots,n-1\}\) has no exits ever and all cars park and all
spots fill in finite time. Thus \(B_1\) is certain. For an event \(H\)
of the interior inputs, possibly specifying any part of the isolated
history, put
\[
 W_n(H)=q\,\Prob(B_n\cap H),\qquad f_n=W_n(\Omega).
\]

\begin{lemma}[Factorization with histories]\label{factor}
For fixed integers \(x_0<\cdots<x_k\), the probability that precisely
these sites are permanent vacancies in \([x_0,x_k]\) and the successive
interiors satisfy \(H_1,\ldots,H_k\) in translated coordinates is
\begin{equation}\label{chain}
 v\prod_{j=1}^k W_{x_j-x_{j-1}}(H_j).
\end{equation}
On the vacancy event the interior histories coincide with their
isolated histories.
\end{lemma}

\begin{proof}
No car can reach a permanent vacancy. Nearest-neighbor motion thus
separates the interiors and the two exterior half-lines. None has an
exit, each interior spot fills and, by Lemma~\ref{lem:density}, all
interior cars park almost surely. Conversely, require the boundary
sites to be spots, each isolated interior to satisfy its \(B\) event,
and both isolated half-lines to have no exits. The combined evolutions
then agree step by step with the full process since the boundary sites
receive no arrivals. This proves the event identity up to a null set.

Write \(\gamma_-,\gamma_+\) for the exterior no-exit probabilities.
The single-boundary case gives \(q\gamma_-\gamma_+=v\).
For \(k+1\) boundaries the independent inputs give a factor
\(q^{k+1}\gamma_-\gamma_+=vq^k\) times the product of the interior
probabilities \(\Prob(B_{x_j-x_{j-1}}\cap H_j)\), proving \eqref{chain}.
\end{proof}

\begin{lemma}[Gap law]\label{cat}
For \(j\ge0\),
\[
 f_{2j+1}=q\,\Cat_j(pq)^j,\qquad f_{2j+2}=0,\qquad
 \Cat_j=\frac1{j+1}\binom{2j}{j}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{factor}, \(f_n\) is the conditional probability given
\(V_0\) that the next permanent vacancy is at \(n\). Hence
\(\sum_n f_n=1\).
On \(B_n\) there are equally many cars and spots, forcing \(n=2j+1\).
Let \(b_j\) be the sum over balanced initial words of the conditional
probabilities of \(B_{2j+1}\) given the word. These depend only on the
walk and priority laws, so \(f_{2j+1}=qb_j(pq)^j\) with \(b_j\)
independent of \(p\). Normalization for every \(0<p<1/2\) gives
\[
 \sum_{j\ge0} b_j x^j=\frac1q=\frac{1-\sqrt{1-4x}}{2x},
 \qquad x=pq\in(0,1/4).
\]
Since \(b_j\le4^j\), comparison with the binomial expansion gives
\(b_j=\Cat_j\).
\end{proof}

Varin's block size \(2j\) counts the sites strictly between holes.
Her stationary block at the origin is biased by \(2j+1\), with the
origin uniform from the left hole up to but excluding the right one.
Conditioning on \(V_0\) cancels this bias \cite[Theorem~1.8]{Varin}.

For \(k\ge0\) let \(u(k)=\Prob(V_k\mid V_0)\). Thus \(u(0)=1\)
and by \eqref{chain}, \(u(k)\) for \(k>0\) sums the products
\(f_{n_1}\cdots f_{n_j}\) over all compositions of \(k\).
For ordered gaps we extend \(u\) by setting \(u(k)=0\) for \(k<0\).

\begin{lemma}[Renewal error]\label{renew}
For some \(K_p<\infty\) and every integer \(k\),
\[
 |u(k)-v|\le K_p e^{-Ik_+},\qquad k_+=\max\{k,0\}.
\]
\end{lemma}

\begin{proof}
For \(|z|<1\), Lemma~\ref{cat} and the composition sum yield
\begin{align*}
 f(z)&=\sum_{n\ge1} f_n z^n=\frac{1-\sqrt{1-4pqz^2}}{2pz},\\
 U(z)&=\sum_{k\ge0}u(k)z^k=\frac1{1-f(z)}
     =\frac{1-2pz+\sqrt{1-4pqz^2}}{2(1-z)}.
\end{align*}
Use the square root equal to \(1\) at zero and set \(f(0)=0\).
The coefficients of \((1-z)U(z)\) are \(1,-p\) at indices \(0,1\),
and \(-\Cat_{j-1}(pq)^j\) at \(2j\) for \(j\ge1\), with all others
zero. They sum absolutely to \((1-2p+\sqrt{1-4pq})/2=v\).
Taking the partial sum through \(k\ge1\) gives
\[
 0\le u(k)-v=\sum_{2j>k}\Cat_{j-1}(pq)^j
 \le\sum_{2j>k}r^{2j}\le r^k/(1-r^2).
\]
Enlarge the constant for \(k\le0\).
\end{proof}

\section{Centering and upper bounds}

For \(i,j\in J_n\), with \(i\ne j\) in the second definition, use
the isolated histories to set
\[
 K_t(n,i)=W_n(A_t(i)=1),\qquad
 L_t(n,i,j)=W_n(A_t(i)=A_t(j)=1).
\]
A car site lies in a unique gap interior. Summing \eqref{chain} over
the endpoints \(-i,n-i\) of the gap containing \(0\) gives
\begin{align}
 \mu_t&=v\sum_{n\ge2}\sum_{i=1}^{n-1}K_t(n,i),\label{mu}\\
 S_t(d)&=v\sum_{n\ge d+2}\sum_{i=1}^{n-1-d}L_t(n,i,i+d).\label{same}
\end{align}
For distinct gaps let the second gap have length \(m\) and left
endpoint \(d-j\), \(1\le j<m\). The signed distance between the inner
boundaries is \(k=d-(n-i)-j\). For \(k>0\) each chain of intervening
gaps gives one composition of \(k\). For \(k=0\) the shared vacancy
occurs once in \eqref{chain}, giving the empty chain weight \(u(0)=1\).
For \(k<0\) distinct ordered gaps are impossible. Thus
\[
 D_t(d)=v\sum_{n,m\ge2}\sum_{i=1}^{n-1}\sum_{j=1}^{m-1}
 K_t(n,i)K_t(m,j)u(k).
\]
Subtracting the square of \eqref{mu} gives
\begin{equation}\label{signed}
 E_t(d)=v\sum_{n,m\ge2}\sum_{i=1}^{n-1}\sum_{j=1}^{m-1}
 K_t(n,i)K_t(m,j)[u(k)-v].
\end{equation}
The sums converge absolutely by \eqref{mu} and boundedness of \(u\).
In particular the bracket equals \(-v\) when \(k<0\).

\begin{lemma}[Confinement]\label{walk}
Let \(Q_n(i,s)\) be the probability that a simple symmetric walk
from \(i\in J_n\) stays in \(J_n\) through step \(s\).
For \(n\ge2\), \(s\ge1\) and \(\lambda_n=\cos(\pi/n)\),
\[
 \sin(\pi i/n)\lambda_n^s\le Q_n(i,s)
 \le\sqrt{n-1}\,\lambda_n^s
 \le\sqrt n\,e^{-\pi^2s/(2n^2)}.
\]
\end{lemma}

\begin{proof}
The transition matrix \(P_n\) killed at \(0,n\) is symmetric with
eigenvectors \((\sin(k\pi i/n))_{i\in J_n}\) and distinct eigenvalues
\(\cos(k\pi/n)\), \(1\le k<n\), by the sine addition formula.
Its Euclidean operator norm is \(\lambda_n\), giving the upper bound
on each entry of \(P_n^s\mathbf1\). The first sine vector is at most
\(\mathbf1\) coordinatewise. Applying \(P_n^s\) preserves the inequality
and gives the lower bound. Finally \(\tan x\ge x\) gives
\(\log\cos x\le-x^2/2\) on \([0,\pi/2)\), and \(\lambda_2=0\).
\end{proof}

On \(B_n\) the initial word is balanced and each surviving car's
assigned walk stays in \(J_n\) through time \(t\). Balance has
probability at most \(r^{n-1}\), since for \(n=2j+1\) it has probability
\(\binom{2j}{j}(pq)^j\) and otherwise is impossible. Dropping all other
conditions leaves independent restrictions on the types and the walks.
Lemma~\ref{walk} thus gives, with \(K=q/r\),
\begin{equation}\label{weights}
 \begin{aligned}
 K_t(n,i)&\le K\sqrt n\,e^{-In-\pi^2t/(2n^2)},\\
 L_t(n,i,j)&\le Kn\,e^{-In-\pi^2t/n^2}.
 \end{aligned}
\end{equation}

\begin{lemma}\label{sum}
Fix \(b>0\) and \(M\ge0\). Let \(s_t\) be nonnegative integers with
\(s_t/h\to a\ge0\). For relatively closed \(G\subset(0,\infty)\),
\[
 \limsup_{t\to\infty}\frac1h\log
 \sum_{\substack{s\ge\max\{1,s_t\}\\s/h\in G}}
 s^M e^{-Is-b\pi^2t/s^2}
 \le-\inf_{\ell\in G,\,\ell\ge a}F_b(\ell),
\]
where \(\log0=-\infty\) and \(\inf\varnothing=+\infty\).
\end{lemma}

\begin{proof}
For \(s\le Bh\) the sum is bounded by \((Bh)^{M+1}\) times the
largest admissible \(e^{-hF_b(s/h)}\), with an empty sum zero.
Any sequence of minimizing ratios with bounded costs has a subsequence
converging in \((0,B]\), since \(F_b\) diverges at zero. Its limit
lies in \(G\) and is at least \(a\). This proves the bound for the
truncated sum. The tail is at most
\(e^{-IBh/2}\sum_{s\ge1}s^M e^{-Is/2}\). Let \(B\to\infty\).
\end{proof}

\begin{proposition}\label{upper}
For fixed \(a>0\) and \(d=\lfloor ah\rfloor\),
\begin{align*}
 \limsup_{t\to\infty}h^{-1}\log S_t(d)&\le-R_1(a),\\
 \limsup_{t\to\infty}h^{-1}\log|E_t(d)|&\le-R_4(a),\\
 \limsup_{t\to\infty}h^{-1}\log\mu_t&\le-R_{1/2}(0).
\end{align*}
\end{proposition}

\begin{proof}
For \eqref{same} and \eqref{mu}, use \eqref{weights} and count at
most \(n\) offsets per length. Apply Lemma~\ref{sum} with
\(G=(0,\infty)\) and powers \(2\) and \(3/2\), respectively.

In \eqref{signed} put \(s=n+m+k_+\). For either sign of \(k\),
\(d=(n-i)+j+k\le s\). Convexity gives
\[
 n^{-2}+m^{-2}\ge 8/(n+m)^2\ge 8/s^2.
\]
By Lemma~\ref{renew} and \eqref{weights} each absolute summand is
at most a constant times \(\sqrt{nm}\,e^{-Is-4\pi^2t/s^2}\).
For given \(s\) there are at most \(s^4\) choices of \(n,m,i,j\),
which determine \(k\), and \(\sqrt{nm}\le s\).
Lemma~\ref{sum} with \(s_t=d\) and \(M=5\) proves the middle bound.
\end{proof}

\section{Survival in a common gap}

We first compare a block evolving in isolation with the full process.
The argument specializes the car-removal comparison of Przykucki,
Roberts and Scott \cite[Theorem~1.6]{PRS}.

\begin{lemma}[Comparison]\label{compare}
Use the same inputs on an interval in both processes. At every time
each spot filled in isolation is filled in the full process, and each
car active in isolation is active at the same position in the full process.
\end{lemma}

\begin{proof}
Both assertions hold initially. If they hold at time \(s\), each
car jumping in isolation makes the same jump in the full process.
Thus a spot newly filled in isolation either was already filled in the
full process or receives an arrival and fills at this step.

A car remaining active in isolation did not exit. If its destination
had no spot or was filled by time \(s\) in isolation, the car cannot
park there in the full process. Otherwise it lost to an arrival with
smaller priority. That arrival is also present in the full process,
so the car cannot win even if the spot is still vacant there. This
proves both assertions at time \(s+1\).
\end{proof}

\begin{lemma}[Clearing a block]\label{clear}
Set \(T(L)=\lceil10(L+1)^2\log(L+1)\rceil\). For all sufficiently
large integers \(L\), uniformly over even \(0\le m\le L\), an isolated
block of \(m\) sites has no exits and finishes parking all cars and
filling all spots by \(T(L)\) with probability at least
\[
 \frac{r^m}{2(m/2+1)(m+1)}.
\]
\end{lemma}

\begin{proof}
For \(m=0\) the event is certain. For \(m=2j\ge2\), Lemma~\ref{cat}
gives \(\Prob(B_{m+1})=\binom mj(pq)^j/(j+1)\).
On \(B_{m+1}\), failure to finish by \(T=T(L)\) implies balance and
the existence of an active car whose walk stayed inside through \(T\).
By independence of types and assigned walks, a union bound over the
\(m\) starts and Lemma~\ref{walk} bound the probability of this
intersection by
\[
 \binom mj(pq)^j m\sqrt{m+1}\exp\left(-\frac{\pi^2T}{2(m+1)^2}\right).
\]
Dividing by \(\Prob(B_{m+1})\) gives at most
\((L+1)^{5/2-5\pi^2}=o(1)\). At least half the probability remains
for large \(L\). Now use \(\binom mj\ge2^m/(m+1)\).
\end{proof}

\begin{proposition}[Lower bounds]\label{lower}
For fixed \(a>0\), \(d=\lfloor ah\rfloor\) and every \(\ell>a\),
\[
 \liminf_{t\to\infty}h^{-1}\log S_t(d)\ge-F_1(\ell).
\]
For every \(\ell>0\), \(\liminf_{t\to\infty}h^{-1}\log\mu_t
\ge-F_{1/2}(\ell)\).
\end{proposition}

\begin{proof}
Take \(g=2\) tagged starts \(0,d\) for the first bound and \(g=1\)
tagged start \(0\) for the second. Denote the desired probability by
\(P_t^{(g)}\) and the rightmost tagged start by \(D\). Fix
\(\ell>\lim_{t\to\infty}D/h\).

\emph{Partition of the interval.}
Around each tag \(x\) reserve the integer interval \([x-w,x+w]\)
with \(w=\lceil t^{1/4}\rceil=o(h)\). For two tags the intervening
length \(d-2w-1\) tends to infinity. If it is odd, reserve one extra
site on the right of the first interval. Put
\[
 e=2\left\lfloor\frac{\ell h-(D+2w+1)}4\right\rfloor,\qquad
 J=[-w-e,D+w+e]\cap\Z,\qquad L=|J|.
\]
For large \(t\), \(e\) is even and nonnegative, and
\(0\le\ell h-L<4\). The unreserved blocks have even lengths, namely
\(e\) on either side and, for two tags, the adjusted intervening
length. The number \(c\) of reserved sites is at most \(g(2w+1)+1\).

\emph{Clearing and protection.}
Let \(H\) require cars at all reserved sites and the clearing event of
Lemma~\ref{clear} in each unreserved block in isolation, with \(T=T(L)\).
These conditions use disjoint inputs and there are at most three blocks.
Thus
\[
 \Prob(H)\ge p^c r^{L-c}[2(L+1)^2]^{-3}.
\]
On \(H\), Lemma~\ref{compare} ensures that every spot in \(J\) fills
by \(T\) in the full process, regardless of arrivals from other blocks or
outside \(J\). The reserved sites have no spots. Hence \(J\) contains
no permanent vacancy. By Lemma~\ref{lem:density}, almost surely the
nearest permanent vacancies to its left and right are consecutive.
Their gap contains all of \(J\) in its interior and may be larger.

Let \(U\) require each tagged assigned walk to stay in its original
symmetric interval through \(T\). The tagged directions are independent
of \(H\) and of one another. Each walk starts midway between the
killing boundaries \(x-w-1\) and \(x+w+1\). By Lemma~\ref{walk},
\begin{equation}\label{prep}
 \Prob(H\cap U)\ge
 r^L(p/r)^c[2(L+1)^2]^{-3}\lambda_{2w+2}^{gT}.
\end{equation}
All tags remain active through \(T\) on this event, since they visit
only sites without spots. We have \(T=O(h^2\log h)=o(t)\).
By \(\log\cos z=-z^2/2+O(z^4)\) at zero, the negative logarithm of
the right side of \eqref{prep} is
\[
 IL+O(c+\log L+T/w^2)=I\ell h+o(h),
\]
since \(c=O(t^{1/4})\) and \(T/w^2=O(t^{1/6}\log t)\).

\emph{Confinement after clearing.}
Given the block inputs, reserved types and tagged directions through
\(T\), the future tagged increments are independent fair signs.
From any position in \(J\), the chance of staying there for \(t-T\)
more steps is at least \(2\lambda_{L+1}^{t-T}/(L+1)\), by
Lemma~\ref{walk} and \(\sin(\pi/(L+1))\ge2/(L+1)\).
This bound is uniform over both parities. On \(H\cap U\), confinement
keeps each tag active because every spot in \(J\) is already filled.
The starts lie in the same gap, so
\[
 P_t^{(g)}\ge\Prob(H\cap U)
       \left(\frac{2}{L+1}\lambda_{L+1}^{t-T}\right)^g .
\]
Finally,
\[
 (t-T)\log\lambda_{L+1}
 =-\frac{\pi^2(t-T)}{2(L+1)^2}+O\left(\frac{t}{(L+1)^4}\right)
 =-\frac{\pi^2}{2\ell^2}h+o(h).
\]
Together with \eqref{prep} this gives
\(\log P_t^{(g)}\ge-hF_{g/2}(\ell)+o(h)\) for both choices of \(g\).
\end{proof}

\section{Proofs of the main results}

The derivative \(F_b'(\ell)=I-2b\pi^2/\ell^3\) changes sign from
negative to positive at \(\ell_b=(2b\pi^2/I)^{1/3}\). Thus
\[
 R_b(a)=F_b(\max\{a,\ell_b\}),\qquad F_b(\ell_b)=\tfrac32 I\ell_b.
\]

\begin{proof}[Proof of Theorem~\ref{thm:cov}]
Fix \(a>0\). Since \(\inf_{\ell>a}F_1(\ell)=R_1(a)\) by continuity,
Propositions~\ref{upper} and~\ref{lower} give
\[
 S_t(d)=\exp\{-hR_1(a)+o(h)\},\qquad d=\lfloor ah\rfloor.
\]
This includes the boundary minimum, by taking \(\ell\downarrow a\)
after the limit inferior in \(t\). At \(\widehat\ell=\max\{a,\ell_4\}\),
\[
 R_4(a)=F_1(\widehat\ell)+3\pi^2/\widehat\ell^2>R_1(a).
\]
For any \(0<\eta<R_4(a)-R_1(a)\), Proposition~\ref{upper} now gives
\(|E_t(d)|\le e^{-\eta h}S_t(d)\) for all large \(t\). By \eqref{split},
\[
 0<(1-e^{-\eta h})S_t(d)\le C_t(a)\le(1+e^{-\eta h})S_t(d).
\]
Taking logarithms proves the limit. The minimum formula and the sign
of \(F_1'\) yield the stated branches and strict increase above \(\ell_1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Propositions~\ref{upper} and~\ref{lower} at the minimizing length
\(\ell_{1/2}=\ell_*\) give
\(\log\mu_t=-hR_{1/2}(0)+o(h)\), with
\(R_{1/2}(0)=\tfrac32 I\ell_*=\tfrac32(\pi I)^{2/3}\).
For \(G_\epsilon=\{\ell>0:|\ell-\ell_*|\ge\epsilon\}\), restrict
\eqref{mu} to lengths \(n/h\in G_\epsilon\). By \eqref{weights} and
Lemma~\ref{sum},
\[
 \limsup_{t\to\infty}h^{-1}\log
 \Prob(A_t(0)=1,\,N/h\in G_\epsilon)
 \le-\inf_{\ell\in G_\epsilon}F_{1/2}(\ell).
\]
The infimum exceeds \(R_{1/2}(0)\) by some \(\delta_\epsilon>0\)
since \(F_{1/2}\) diverges at both ends and has a unique minimizer.
Dividing by \(\mu_t\) proves the claim for any
\(0<c_\epsilon<\delta_\epsilon\).
\end{proof}

\section*{Statements and Declarations}
\noindent\textbf{Data availability.}
The proofs are analytical and use no empirical datasets.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}